\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=16.4cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={An inertia-spectrum criterion for nonnegative MTW curvature on SO(3)},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\title{An inertia-spectrum criterion for nonnegative MTW curvature on SO(3)}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par
     \vskip 6pt}
  \endgroup}
\makeatother
\date{}
\begin{document}
\begin{abstract}
We characterize the left-invariant Riemannian metrics on $\mathrm{SO}(3)$ with nonnegative orthogonal Ma--Trudinger--Wang curvature by a sequence of rational polynomial inequalities in the two normalized inertia parameters, with a uniform error bound. For all metrics passing the sectional-curvature condition, the cut locus of the identity consists exactly of half-turns. The admissible inertia set is globally subanalytic; it contains triaxial examples with strictly positive orthogonal MTW curvature and excludes an explicit positive-sectional-curvature rectangle. We also give a uniform lower bound for the short-axis family and a quantitative restriction at the collapsing end.
\end{abstract}
\maketitle
\section{Introduction}
The regularity of optimal transport for general cost functions is governed in part by a fourth-order curvature condition. Ma, Trudinger and Wang \cite{MTW} introduced this condition to obtain second-derivative estimates for the transport potential; Loeper \cite{Loeper} established the geometric necessity of its weak form for continuity of transport maps under suitable hypotheses. For the squared Riemannian distance cost, its value along the diagonal is proportional to sectional curvature, but the sign away from the diagonal depends on the geodesic flow and the domain of its minimizing branch. The product and submersion results of Kim and McCann \cite{KM} give powerful positive constructions.

In their survey relating optimal transport to information geometry, Khan and Zhang \cite[Question 3, p.~25]{KZ} ask which left-invariant metrics on \(\mathrm{SO}(3)\) have nonnegative MTW curvature. This group offers a concrete setting in which sectional curvature is an explicit function of the inertia spectrum, while the MTW condition involves the entire minimizing region. We use the vector--covector orthogonality convention in \cite[Definition 2]{KZ}: at every smooth point pair \((x,y)\), the MTW form must be nonnegative on \((\xi,\eta)\) with \(\eta(\xi)=0\). Our goal is an exact inertia-spectrum criterion applicable also to triaxial metrics, with error estimates valid as the smallest inertia tends to zero.

Identify \(\mathfrak{so}(3)\) with Euclidean \(\mathbb R^3\), with the cross product as Lie bracket and \(\exp u\) representing rotation by angle \(|u|\) about the axis \(u\). Every left-invariant metric is represented at the identity by a symmetric positive definite inertia matrix. Rotation of the axes by a positively oriented orthogonal map is a group automorphism, and scaling the metric by a positive constant preserves the sign of MTW. Thus we normalize the sorted spectrum to
\[
  A=\operatorname{diag}(a,b,1),\qquad 0<a\le b\le1.
\]
We use the cost \(c=d_A^2/2\). Multiplying the cost by \(2\) divides its MTW form in a fixed vector--covector pair by \(2\), leaving the sign unchanged.

\begin{theorem}\label{thm:main}
There is an explicitly generable sequence of rational polynomials \(B_k(a,z)\), independent of the input metric, such that the squared-distance cost of \(A\) satisfies the orthogonal MTW(0) condition precisely when
\begin{equation}\label{eq:main}
 N=(a-b)^2+2(a+b)-3\ge0,\qquad
 B_k\left(a,\frac{2(1-b)}{a^2}\right)+2^{-k}\ge0
 \quad(k=0,1,\dots).
\end{equation}
The construction of \(B_k\) uses only finite rational operations at each \(k\). These polynomials converge absolutely and uniformly in the telescoping series \(B_0+\sum_{k\ge0}(B_{k+1}-B_k)\), with truncation error at \(B_k\) at most \(2^{-k}\).
The admissible inertia set is globally subanalytic. For a fixed \(a\), the admissible \(b\)-values form a finite union of intervals and isolated points, with a uniform bound on the number of components.
\end{theorem}

Metrics passing the sectional screen with a strictly positive or strictly negative limiting discriminator admit finite-level certificates of that strict sign. Metrics with zero discriminator are characterized by the full sequence \eqref{eq:main}; the subanalytic finiteness statement describes the structure of the admissible set.

\begin{theorem}\label{thm:geometry}
For every \(A\) satisfying \(N\ge0\), the cut locus of the identity is exactly the set of half-turn rotations, and there are precisely two minimizing geodesics at each half-turn. The unit terminal velocities of the two geodesics differ in metric norm by at least \(2\sqrt a\).
\end{theorem}

\begin{theorem}\label{thm:examples}
\begin{enumerate}
\item For \(A=\operatorname{diag}(a,1,1)\), \(0<a\le1\), the half-squared-distance cost has, at all smooth point pairs,
\[
 \mathcal S(\xi,\eta)\ge\frac{a^4}{260\pi^2}|\xi|^2|\eta|^2,\qquad
 \xi\cdot\eta=0,
\]
with Euclidean norms in left-translation coordinates. Each such metric has a relative neighborhood of admissible spectra, including triaxial metrics.
\item The entire rectangle
\[
 |a-1/5|\le10^{-8},\qquad |b-99/100|\le10^{-8}
\]
has strictly positive sectional curvature but fails MTW(0).
\item Along any sequence of admissible spectra with \(a\downarrow0\),
\[
 \limsup\frac{1-b}{a^2}\le
 \frac{\pi^2-8}{\sqrt{\pi^6+\pi^4-96\pi^2+576}}<\frac3{40}.
\]
\end{enumerate}
\end{theorem}

The sectional-curvature test is classical \cite{Brown}, the axisymmetric cut locus is described by Podobryaev and Sachkov \cite{PS}, and the short-axis family is nonnegative by the product and submersion results \cite{KM}. Our analysis identifies the cut locus throughout the nonnegative sectional-curvature regime, derives the convergent inertia-only classification, and separates strict positive and negative examples quantitatively. In particular, positive sectional curvature alone does not ensure nonnegative MTW curvature on this group.

Section~2 proves Theorem~\ref{thm:geometry} by continuation from the round metric and gives a uniform velocity box. Section~3 constructs the division-free MTW numerator in a twelve-dimensional truncated polynomial algebra and extends it analytically to \(a=0\). Section~4 constructs the discriminator, the rational polynomials and the globally subanalytic admissible set, proving Theorem~\ref{thm:main}. Sections~\ref{sec:short}, \ref{sec:negative} and~\ref{sec:collapse} establish the three assertions in Theorem~\ref{thm:examples}, respectively.

\section{Sectional screening and the closed hemisphere}
\subsection{Curvature and diameter}
At a diagonal point the MTW form of \(c=d^2/2\) is \(2/3\) of the sectional-curvature numerator of \(\xi,\eta^\sharp\). To see the normalization, take the second derivative in the source of \(d^2(x,\mathrm{Exp}_x v)/2\). The Jacobi field with endpoint values \((\xi,0)\) satisfies \(J''=-R(J,v)v\) in a parallel frame. Perturbing the field \((1-t)\xi\) and integrating gives \(-J'(0)=\xi-R(\xi,v)v/3+O(|v|^3)\). The negative second derivative with respect to the initial momentum then gives the stated \(2/3\) contraction. In particular nonnegative MTW implies nonnegative sectional curvature.

For inertia entries \(x,y,z>0\), the principal-plane sectional curvature is
\[
 K_{xy}=\frac{(x-y)^2+2z(x+y)-3z^2}{4xyz}.
\]
Indeed with an orthonormal left-invariant frame \(E_i\), the circular bracket coefficients are \(\lambda_k=x_k/\sqrt{xyz}\), and Koszul's formula gives \(\nabla_{E_i}E_j=(\lambda_k-\lambda_i+\lambda_j)E_k/2\) in circular order and \(\nabla_{E_i}E_i=0\). Substitution into \(R(E_i,E_j)E_j\) gives the displayed expression, and the off-diagonal components of the curvature operator vanish because \(\nabla_{E_i}E_j\) lies along the third axis for distinct \(i,j\). This is also the sectional criterion of \cite[Proposition 3.1]{Brown}.

For our sorted entries, \(N<0\) is excluded. If \(N\ge0\), solving its quadratic in \(b\) and using \(b\ge a\) gives
\[
 b\ge a-1+2\sqrt{1-a},\quad b\ge3/4,\quad
 0\le\delta=\frac{1-b}{a^2}\le4/9 .
\]
For \(a\le3/4\), the bound on \(1-b\) follows by writing \(1-b\le (1-\sqrt{1-a})^2=a^2/(1+\sqrt{1-a})^2\); for \(a\ge3/4\) use \(1-b\le1-a\). The first lower bound and \(b\ge a\) imply \(a+b>1\). Subtracting successive principal curvatures gives \(K_{12}\le K_{13}\le K_{23}\); for example their numerator differences are \(4(1-b)(1+b-a)\) and \(4(b-a)(a+b-1)\), respectively. Thus
\begin{equation}\label{eq:curv}
 0\le K\le K_{23}=1-\frac{(a+b-1)(3a+1-b)}{4ab}<1 .
\end{equation}
Interpolate by \(a_\lambda=1-\lambda(1-a),b_\lambda=1-\lambda(1-b)\), \(0\le\lambda\le1\). The numerator \(N_\lambda=1-2\lambda(2-a-b)+\lambda^2(a-b)^2\) is nonincreasing: \((a-b)^2\le2-a-b\). All these metrics satisfy \eqref{eq:curv}. Every rotation is reached by a group-exponential curve with length at most \(\pi\) because \(A\le I\). Rauch comparison gives conjugate radius strictly larger than \(\pi\), uniformly along this compact metric path.

\subsection{Continuation of minimizing branches}
Lift the group to the unit quaternions with starting point \(1\); let \(s(q)=\operatorname{Re}q\). The preimage of half-turns is the equator \(s=0\). Let \(D=\{s\ge0\}\) be the closed hemisphere.
If \(\gamma:[0,1]\to\mathrm{SO}(3)\) is a minimizing geodesic from \(1\) to a half-turn \(g\), then \(\widetilde\gamma(t)=g\gamma(1-t)\) is another minimizer with the same endpoints, since \(g^2=1\) and the metric is left invariant. Equality at every time would imply \(\gamma(1/2)=g\gamma(1/2)\), forcing \(g=1\), a contradiction. Their terminal velocities differ by uniqueness of the geodesic equation. No minimizing geodesic can extend minimally past \(g\), since replacing its earlier part by the other minimizer would produce a length-minimizing curve with a corner. The alternative lift ends at \(q^{-1}=-q\) for \(s(q)=0\). Therefore every \(q\in D\) is the endpoint of the lift of some projected minimizing geodesic; an interior endpoint cannot be approached through the equator.

We claim that the projected minimizing geodesic with prescribed lifted endpoint \(q\in D\) is unique for all metrics on the path. Let \(J\subset[0,1]\) be the set of parameters for which this holds simultaneously for every \(q\in D\). The round metric gives \(0\in J\). To prove openness, suppose a sequence of parameters converged to one in \(J\) while two distinct minimizers to the same lifted endpoint existed. The endpoints and initial velocities have convergent subsequences, since lengths are at most \(\pi\) and the metrics have uniform positive lower bounds along the path. Their limits are minimizers by continuous dependence of distances and coincide by uniqueness. The metric-dependent lifted exponential map has invertible velocity derivative at that common limit, by the conjugate-radius bound. The inverse function theorem with parameter now excludes the two nearby velocities with the same endpoint.

For closedness, take a convergent sequence of parameters in \(J\). Write \(u_j(q)\) for their unique lifted minimizing initial velocities. Compactness of initial velocities and uniqueness give continuity in \(q\). Each branch agrees locally with the smooth exponential inverse. The differential of these inverse branches is uniformly bounded on the family of velocities of metric length at most \(\pi\) by compactness and the conjugate-radius estimate. Integrating these bounds along short hemispherical curves gives equicontinuity on \(D\). A subsequence converges uniformly to a continuous minimizing branch \(u(q)\) for the limiting metric; it agrees locally with the smooth exponential inverse.

Suppose another minimizer leads to the same lifted \(q\). Its local inverse defines a smooth half-energy, which is at least the chosen branch's half-energy on \(D\), with equality at \(q\). In the interior their first derivatives agree, and the first variation of energy yields equal terminal velocities. At the equator their tangential first derivatives agree, so their terminal velocities have equal tangential projections. The equal lengths and approach from the interior of \(D\) give equal normal components: both are nonnegative in the outward normal direction. Hence the terminal velocities coincide there, and uniqueness for the geodesic initial-value problem forces the two curves to agree. This establishes closedness of \(J\).

It follows that \(J=[0,1]\). At an interior point the projected geodesic is unique and nonconjugate, so it is outside the cut locus. Each equatorial point has one minimizing branch to each lift, and no others. These points constitute the cut locus. Along every nonzero geodesic issued from the identity the first zero of \(s(q)\) is its first cut point, since every unit-speed geodesic reaches its cut locus by length \(\pi\).

\subsection{Uniform transversality and a velocity box}
Let \(v_1,v_2\) denote the unit terminal velocities of the two projected minimizers at a half-turn, of length \(L\le\pi\). The tangential derivatives of the length agree along the half-turn surface, so their tangent projections agree and the normal components are equal in magnitude and opposite. Reverse both curves starting at the same lifted endpoint. The reversed lifted endpoints are opposite quaternions, which in the covering metric have distance at least \(2\pi\sqrt a\) (the bi-invariant metric on this quaternion sphere has the unit round length multiplied by two). By \(K\ge0\) and the absence of conjugate points at length \(\pi\), the exponential map on the tangent ball of radius \(\pi\) is nonexpanding by Rauch comparison. Apply it to the segment joining \(-Lv_1\) and \(-Lv_2\), to obtain
\[
 L|v_1-v_2|_A\ge2\pi\sqrt a.
\]
This proves the last assertion of Theorem \ref{thm:geometry}. At the equator the dual norm \(|ds|_{A^{-1}}\ge1/2\), since the metric is bounded above by the bi-invariant one. For a lifted geodesic reaching its first cut point at time one, the estimate therefore gives
\begin{equation}\label{eq:transverse}
 s'(1)\le-\pi\sqrt a/2 .
\end{equation}

The small-inertia limit calls for a bound in angular velocity rather than just a bound in energy.
\begin{lemma}[Uniform velocity box]\label{lem:box}
If \(N\ge0\), every time-one minimizing initial angular velocity lies in \([-16,16]^3\).
\end{lemma}
\begin{proof}
The Euler equations for body angular velocity \(\Omega\) are
\begin{equation}\label{eq:euler}
 \dot\Omega_1=-\delta a\Omega_2\Omega_3,\quad
 \dot\Omega_2=\frac{1-a}{b}\Omega_3\Omega_1,\quad
 \dot\Omega_3=(a-b)\Omega_1\Omega_2.
\end{equation}
They follow from \(\dot m=m\times\Omega,\ m=A\Omega\), which is the stationary-action equation using \(\delta\Omega=\dot v+\Omega\times v\) with fixed endpoints. For a minimizer until time one, \(a\Omega_1^2+b\Omega_2^2+\Omega_3^2=L^2\le\pi^2\), whence \(|\Omega_\perp|\le\pi/\sqrt b<4\) and \(|\dot\Omega_1|\le (4/9)\pi^2/(2\sqrt b)<4\), by \(2\sqrt b|\Omega_2\Omega_3|\le b\Omega_2^2+\Omega_3^2\).
If \(|\Omega_1(0)|\ge16\), take \(t=2\pi/|\Omega_1(0)|\le\pi/8\). Let \(q_0(r)\) be the pure first-axis lift at constant body velocity \(\Omega_1(0)e_1\), so \(q_0(t)=-1\), and write \(q(r)\) for the actual lift. The relative product \(q(r)q_0(r)^{-1}\) has derivative \(\tfrac12 q(r)(0,\Omega(r)-\Omega_1(0)e_1)q_0(r)^{-1}\). In the bi-invariant metric of twice the unit-quaternion round length its speed is therefore at most \(|\Omega_\perp(r)|+|\Omega_1(r)-\Omega_1(0)|\le4+4r\). The distance between the two lifts at time \(t\) is at most \(4t+2t^2<\pi\). Since the distance of \(-1\) to the equator is precisely \(\pi\) in this normalization, the actual lift has negative scalar part at \(t\), contrary to the closed-hemisphere property. The asserted box bound follows.
\end{proof}

\section{The MTW numerator from the exponential differential}
Write \(\Psi(g)=d_A(1,g)^2/2\) and \(c(x,y)=\Psi(x^{-1}y)\). By left translation it suffices to take \(x=1\). Let \(E(p)\) be the time-one endpoint for initial momentum \(p=Au\), and let \(F(u)=E(Au)\). Write \(M(u)\,du=dF(u)[du]F(u)^{-1}\), the right-translated derivative. By Theorem \ref{thm:geometry}, all closed minimizing branches have \(M\) invertible, and \(d=\det M>0\) by continuation along each radial segment from \(M(0)=I\). On the closed minimizing region all derivatives below are those of the smooth extension of the chosen branch. Throughout, \(\exp\) denotes the Lie group exponential and \(E(p)\) the time-one Riemannian endpoint for momentum \(p\).

The first variation gives \(-d_xc=p\) at the identity in Lie algebra coordinates. For the source curve \(x(t)=\exp(t\xi)\), define \(p(t)\) by \(F(A^{-1}p(t))=\exp(-t\xi)E(p)\). The source second derivative is
\begin{equation}\label{eq:hessian}
 H(\xi,p)=\left.\partial_t^2\Psi(\exp(-t\xi)E(p))\right|_{t=0}
 =\xi^t AM(u)^{-1}\xi .
\end{equation}
Indeed the first derivative along this curve is \(-p(t)\cdot\xi\), since its body velocity is constant; \(p'(0)=-AM^{-1}\xi\).

Along \(y(t)=E(p+t\eta)\), differentiating the momentum relation gives \(c_{xy}y'=-\eta\) and \(c_{xy}y''=-c_{xyy}[y',y']\). Substituting the latter equality in \(-\frac{d^2}{dt^2}H(\xi,p+t\eta)\) gives the contraction
\[
 (c_{ij,r}c^{r,s}c_{s,kl}-c_{ij,kl})
       \xi^i\xi^j(y')^k(y')^l .
\]
Thus the MTW form in the vector--covector convention is exactly
\begin{equation}\label{eq:mtw}
 \mathcal S(\xi,\eta)=-\partial_\eta^2 H(\xi,p).
\end{equation}
The orthogonality condition remains \(\xi\cdot\eta=0\).

Put \(z=2(1-b)/a^2\), so \(0\le z\le1\) for all sectional-curvature candidates. Extend to the full square \((a,z)\in[0,1]^2\) by setting \(b=1-za^2/2\ge1/2\) and \(\delta=z/2\), even along \(a=0\). All formulas for the flow will extend there. Represent all test directions using four quaternion charts: take a real quaternion \(r\) with one coordinate equal to one and the other three coordinates in \([-1,1]\), and set
\[
 \xi=\operatorname{Im}(r e_1\bar r),\qquad
 \eta=\operatorname{Im}(r e_2\bar r),\qquad
 w=\operatorname{diag}(b,a,ab)\eta.
\]
Here \(e_i\) denote pure imaginary unit quaternions. These directions are orthogonal and nonzero of equal norm \(|r|^2\). Every orthonormal ordered pair is induced by a rotation, represented by a unit quaternion; dividing by its signed largest coordinate places it in one of these charts and scales both directions by a positive number. Thus these charts test all orthogonal pairs up to homogeneity.

Use the coefficient algebra
\[
 \mathcal A=\mathbb R[\tau,h_1,h_2,h_3]/
       (\tau^3,\,h_i h_j:1\le i,j\le3).
\]
It has basis \(\tau^k,\tau^kh_j,\ 0\le k\le2,\ 1\le j\le3\). Solve the body-velocity equations \eqref{eq:euler} and the quaternion equation
\[
 \dot q=\tfrac12q(0,\Omega),\quad q(0)=1,\quad
 \Omega(0)=u+\tau w+\sum_j h_j e_j .
\]
All coefficients are obtained by ordinary algebraic operations and coefficient extraction on this twelve-dimensional algebra. Define \(Q(\tau)=q(1)|_{h=0}\) and \(Q_j(\tau)=[h_j]q(1)\). The \(j\)-th column of the matrix \(M(u+\tau w)\), modulo \(\tau^3\), is \(2\operatorname{Im}(Q_j\bar Q)\), since the angular velocity of the quaternion lift is one half of the group angular velocity. Write
\[
 d(\tau)=\det M,\qquad W(\tau)=\xi^t A\,\operatorname{adj}(M)\xi,
\]
and index their ordinary coefficients by \(0,1,2\). The polynomial expression without division
\begin{equation}\label{eq:P}
 P=-2\left[W_2d_0^2-W_1d_1d_0+W_0(d_1^2-d_2d_0)\right]
\end{equation}
is defined on the entire extended parameter box. On a closed minimizing branch the coefficient of \(\tau^2\) in \(W/d\) is \([W_2d_0^2-W_1d_1d_0+W_0(d_1^2-d_2d_0)]/d_0^3\). Multiplying by \(-2\) and using \eqref{eq:hessian}--\eqref{eq:mtw} and \(Aw=ab\eta\) gives
\begin{equation}\label{eq:sign}
 P=(ab)^2d_0^3\,\mathcal S(\xi,\eta).
\end{equation}
Its prefactor is strictly positive for each actual metric on this domain.

\subsection{Analytic dependence on the entire compact box}
\begin{lemma}\label{lem:analytic}
The coefficient flow, \(P\), and the unperturbed quaternion scalar at each time in \([0,1]\) are jointly real analytic on a neighborhood of the compact shape, velocity and direction boxes, including \(a=0\).
\end{lemma}
\begin{proof}
On the full square \(a,z\in[0,1]\) and \(u\in[-16,16]^3\), \eqref{eq:euler} preserves \(a\Omega_1^2+b\Omega_2^2+\Omega_3^2\), including at \(a=0\). Hence the last two velocity components are uniformly bounded, and \(\dot\Omega_1\) is uniformly bounded from their product. The unperturbed quaternion norm is one. The unperturbed flows on \([0,1]\) therefore stay in a common compact set. Coefficients of positive total degree in \(\mathcal A\), in increasing degree, solve linear inhomogeneous equations with bounded coefficients whose inhomogeneous terms involve only lower degrees. Induction and Gronwall's inequality give a uniform bound for every coefficient.

The coefficients of the differential equations are analytic in a neighborhood of this compact set because \(b\ge1/2\). The time-dependent solution is jointly analytic in time and parameters on a neighborhood of the closed boxes: local analytic existence and dependence follow from convergent power series for analytic differential equations, and the uniformly bounded real solutions permit finitely many local continuations on \([0,1]\). Thus \(P\) and the unperturbed quaternion scalar at each time are jointly real analytic there, including the degenerate parameter \(a=0\). This extension permits uniform error control at small positive inertia.
\end{proof}

\section{An exact discriminator and its rational polynomial approximation}
For the unperturbed flow define
\begin{align*}
 m(a,z,u)&=\min_{0\le t\le1}\operatorname{Re}q(t;u),\\
 \Phi(a,z,u,r)&=\max\{P(a,z,u,r),-m(a,z,u)\},\\
 G(a,z)&=\min_{u,r}\Phi(a,z,u,r),
\end{align*}
where the minimum is over the velocity box of Lemma~\ref{lem:box} and the four direction charts. The continuous functions attain their minima.
\begin{proposition}\label{prop:disc}
For any actual metric with \(N\ge0\), \(G\ge0\) is equivalent to MTW(0), and \(G>0\) is equivalent to a strictly positive uniform MTW lower bound on Euclidean unit orthogonal pairs in the smooth domain.
\end{proposition}
\begin{proof}
For a metric passing the first inequality of \eqref{eq:main}, Theorem \ref{thm:geometry} and \eqref{eq:transverse} imply \(m>0\) exactly for velocities before the cut, \(m=0\) exactly at the first cut-point endpoint, and \(m<0\) for all later velocities, even if the quaternion scalar later returns to a positive value. The entire minimizing region is included in the fixed velocity box. Therefore \(G<0\) if and only if orthogonal MTW fails in the smooth domain: a negative \(\Phi\) requires \(m>0\) and \(P<0\), and any such violation gives a negative \(\Phi\). At \(m=0\), a negative limiting branch numerator would also yield a negative \(P\) just before the cut by continuity. Hence \(G\ge0\) characterizes MTW(0).

For each fixed actual metric, \(G>0\) is equivalent to a strictly positive uniform MTW lower bound on all Euclidean unit orthogonal pairs on the smooth domain. In one direction \(G>0\) forces a strictly positive numerator on the closed minimizing region; divide by the bounded positive factors in \eqref{eq:sign}, and use the chart normalization. In the other direction, a uniform MTW bound passes to the branch limits at the cut points. The closed minimizing domain has nonvanishing determinant, and the chart vectors have nonzero length, so \(P>0\) there. Everywhere else, \(-m>0\). Thus compactness gives \(G>0\).\end{proof}

\subsection{Rational enclosures for the flow}
We construct rational interval enclosures for the flow on \([0,1]\) from which the coefficients of \(B_k\) are generated. A quadratic system
\[
 Y_i'=\sum_{j,k}c_{ijk}Y_jY_k
\]
can be treated in a finite monomial quotient algebra on a downward-closed monomial set, discarding all other terms. Add a constant component if necessary for constant and linear terms. Let the vector norm be the maximum row sum of absolute values of all retained coefficients. The coefficient sum norm is submultiplicative, so if \(C\) bounds the sum of absolute quadratic coefficients in each equation, the bilinear right-hand side \(B\) satisfies \(\|B(Y,Z)\|\le C\|Y\|\|Z\|\).

On a time step of length \(h=1/m_0\), set \(x=(t-t_0)/h\). From an enclosing input box take a norm bound \(R\) for the initial value and compute the coefficients \(T_j\) by
\[
 Y(x)=\sum_{j\ge0}T_jx^j,\qquad
 T_{j+1}=\frac{h}{j+1}\sum_{\ell=0}^j B(T_\ell,T_{j-\ell}).
\]
The bound \(\|T_j\|\le R(hCR)^j\) follows by induction; the factor \(j+1\) is canceled by the number of summands. If \(\rho=hCR<1\), the convergent series solves the initial-value equation by differentiation and uniqueness. With terms through degree \(q_0\), its tail on the whole interval \(0\le x\le1\) is at most
\begin{equation}\label{eq:tail}
 E=R\rho^{q_0+1}/(1-\rho).
\end{equation}
Compute each coefficient as a closed interval, sum them at \(x=1\), and add \([-E,E]\). To enclose all intermediate values of a component, replace each positive-degree coefficient interval by its convex hull with zero before summing and adding the same tail. In particular a lower bound for a time minimum is the smallest of the whole-step lower endpoints; an upper bound is the smallest upper endpoint at the discrete step endpoints and the initial value. This yields a certified enclosure of the minimum over the full continuous interval.

All arithmetic can be done on dyadic intervals with denominator \(2^\nu\): for multiplication, take the minimum and maximum of the four integer endpoint products and round outward after dividing by \(2^\nu\); for a positive reciprocal, round the corresponding inverted endpoints outward using numerator \(2^{2\nu}\). Polynomial convolution can sum the integer bounds before rounding. In the time recurrence, divide outward by the positive integer \((j+1)m_0\), and in \eqref{eq:tail} round an exact rational bound upward. The formulas rigorously contain each true solution.

\subsection{Uniform small mesh convergence}
\begin{lemma}\label{lem:mesh}
With the grid and time step specified below, the widths of the interval enclosures for \(\Phi\) converge uniformly to zero at rate \(O(1/m_0)\).
\end{lemma}
\begin{proof}
For a given \(m_0\) subdivide the unit shape square and each six-dimensional velocity--direction box into \(m_0\) equal pieces in each coordinate. Use \(m_0\) time steps, \(q_0=2\), and \(\nu=16+4(\lfloor\log_2 m_0\rfloor+1)\) binary fractional digits. Rescaling the formal perturbations \(\tau,h_j\) by \(1/32\) in the initial data and restoring the corresponding powers at output preserves the uniform bounds.

The parameter boxes have diameters \(O(h)\) and the rounding errors are \(O(h^4)\). The initial data and the equation coefficients have interval widths \(O(h)\), because they are finite arithmetic expressions on a bounded box with \(b\ge1/2\). The coefficient bounds proved in Lemma~\ref{lem:analytic} hold uniformly. Work in a fixed slightly larger bounded region. In it, polynomial interval evaluation has width bounded by a constant times the sum of the input widths, plus rounding errors. If the width at one time-step input is \(w\), the width of the first-order increment is \(O(h(w+h))+O(h^4)\), the second-order increment is \(O(h^2)\) in absolute value, and the tail is \(O(h^3)\) when \(h\) is sufficiently small. The latter also guarantees \(\rho<1/2\). The width after the step thus satisfies
\[
 w_{\rm next}\le(1+C_1h)w+C_1 h^2 .
\]
Iteration for \(m_0\) steps gives \(w=O(h)\). This bound ensures the enclosing intervals stay in the chosen region: the first potential exit would have width \(O(h)\) and contain a true bounded solution, which is impossible for small enough \(h\). All estimates are uniform over every parameter box.

Each whole-step interval also has width \(O(h)\), so the interval for the time minimum has width \(O(h)\), by choosing the step attaining the least lower endpoint and comparing with its upper endpoint at the end of that step. The finite arithmetic operations in \eqref{eq:P} and \(\max(P,-m)\) preserve uniform convergence of widths to zero. Because \eqref{eq:P} is polynomial in the flow coefficients, these enclosures use no division by the exponential determinant.
\end{proof}

\subsection{Polynomial generation rule}
For \(k\ge0\), set \(\epsilon=2^{-k-2}\). Start with \(m_0=1\), then double until the following operations succeed.
\begin{enumerate}
\item For every shape square \(D_{ij}\) and every velocity--direction subbox and chart, compute the closed rational interval for \(\Phi\) just described. If a time step has \(\rho\ge1\), refine.
\item For each shape square, take the minimum of all lower endpoints and the minimum of all upper endpoints, yielding \(I_{ij}\). These enclose \(G\) throughout the square because every variable box is nonempty. If any interval \(I_{ij}\) has width above \(\epsilon\), refine.
\end{enumerate}
Lemma~\ref{lem:mesh} guarantees termination. Indeed if all individual boxes have width at most \(\epsilon\), selecting the one with least lower endpoint shows the aggregate interval has width at most \(\epsilon\). Define
\[
 H_*=\max\{1,\max_{ij}\max(|\inf I_{ij}|,|\sup I_{ij}|)\},\qquad
 n_*=\lceil H_* m_0^2/\epsilon\rceil .
\]
Write \(j(v)=\min(m_0-1,\lfloor m_0v\rfloor)\) on \([0,1]\), and \(c_{ij}\) for the midpoint of \(I_{ij}\). The required rational polynomial is
\begin{align}
 B_k(a,z)=\sum_{r,s=0}^{n_*}&c_{j(r/n_*),j(s/n_*)}
       {n_*\choose r}a^r(1-a)^{n_*-r}\notag\\
       &{}\cdot {n_*\choose s}z^s(1-z)^{n_*-s}.\label{eq:B}
\end{align}
To prove the error bound, view \eqref{eq:B} as the expected sampled coefficient for independent binomial variables with parameters \((n_*,a),(n_*,z)\). If each sampled frequency differs from its parameter by at most \(1/m_0\), the corresponding shape square equals or touches the parameter's square. At their common boundary the same \(G\)-value lies in both intervals, so the sampled coefficient differs from \(G(a,z)\) by at most \(2\epsilon\). Since each binomial frequency has variance at most \(1/(4n_*)\), Chebyshev and the union bound give probability at most \(2m_0^2/(4n_*)=m_0^2/(2n_*)\) for the complementary event, with pointwise error at most \(2H_*\). Consequently
\[
 \|B_k-G\|_\infty\le2\epsilon+H_*m_0^2/n_*\le3\epsilon<2^{-k}.
\]
This proves \eqref{eq:main} and the asserted convergence, since \(\|B_{k+1}-B_k\|_\infty\le2^{-k}+2^{-k-1}\). A nonzero \(G\)-value has finite certificates of its strict sign. Multiplying each inequality by positive powers of \(a\) and common positive integer denominators makes it a two-variable integer-coefficient polynomial inequality in \((a,b)\). At mesh parameter \(m_0\) the procedure evaluates \(4m_0^8\) parameter--direction boxes, giving an effective description at each level.

\subsection{Structure of the admissible set}
The discriminator \(G\) is globally subanalytic: the restricted analytic functions on our compact boxes, their maxima, and the quantified minima over compact semialgebraic boxes are definable in the globally subanalytic structure. Here we use closure under Boolean operations and bounded projection. Intersect its nonnegative set with the polynomial sectional and inertia constraints. The semialgebraic coordinate change from \((a,z)\) to \((a,b)\), restricted to actual \(a>0\), preserves definability. Globally subanalytic cell decomposition \cite{Valette} partitions the first axis into finitely many points and intervals, above which the set consists of finitely many graphs and bands between them. In particular every vertical section has a bounded finite number of interval and point components. The graphs may be subdivided analytically; at finite parameter endpoints the bounded boundary functions have convergent one-sided Puiseux expansions. This establishes the subanalytic finiteness statement of Theorem~\ref{thm:main}.

\section{A uniform positive short-axis family}\label{sec:short}
Let \(A=\operatorname{diag}(a,1,1)\), \(0<a\le1\). Nonnegativity also follows from \cite[Theorems 1.2 and 4.5]{KM}: for \(a<1\), the product of the bi-invariant group and a circle of inertia \(\rho=a/(1-a)\) submerses by \((g,\theta)\mapsto g\exp(\theta e_1)\), producing inverse inertia \(I+\rho^{-1}e_1e_1^t\). The circle and round group have nonnegative cross-curvature. We derive the explicit lower bound by tracking the shifted source direction in the minimization formula below.

The Euler equations yield
\[
 E(p)=\exp(p)\exp(\rho^{-1}p_1e_1),\qquad
 W=fI+(1-f)\widehat p\,\widehat p^t-[p]_\times/2,\quad
 f=\tfrac{|p|}{2}\cot\tfrac{|p|}{2},
\]
where \(W\) is the inverse of the right-translated differential of the group exponential, and \([p]_\times v=p\times v\). This inverse follows by inverting the integral \(\int_0^1\exp(t[p]_\times)\,dt\) on the axis and its orthogonal plane. At zero it has its continuous value. The formula for \(E\) is verified directly: its body angular velocity is the rotation of \(p\) about the first axis at angular speed \(-\rho^{-1}p_1\), plus the constant \(\rho^{-1}p_1e_1\), satisfying \eqref{eq:euler} and initial momentum \(p\). On a closed minimizing branch, \(|p|\le\sqrt{p^t A^{-1}p}\le\pi\).

For the right-translated endpoint variation \(\xi\), differentiating \(E\) gives
\[
 W\xi=dp+\rho^{-1}W^t e_1\,dp_1 ,
\]
using \(W\,\operatorname{Ad}_{\exp p}=W^t\). Taking the first component and then pairing with \(\xi\), \eqref{eq:hessian} reduces to
\begin{align}
 H(\xi,p)
 &=\xi^tW\xi-\frac{(e_1^tW\xi)^2}{\rho+W_{11}}\notag\\
 &=\min_{\ell\in\mathbb R}
   \bigl\{X^t WX+\ell e_1^t[p]_\times\xi+\rho\ell^2\bigr\},
   \quad X=\xi-\ell e_1 .\label{eq:minH}
\end{align}
For the second line, expand the quadratic and use \(W-W^t=-[p]_\times\). The denominator is positive since \(W_{11}\ge0\) for \(|p|\le\pi\), and the minimum is unique, with stationarity equation \(\rho\ell=e_1^tWX\). At \(a=1\), use the continuous convention \(\rho=\infty,\ell=0\).

Fix \(p\) and the corresponding minimizing \(\ell\). As \(p\) varies along a line, the expression at frozen \(\ell\) lies above \(H\) and touches it at the chosen point. Its negative second derivative in the direction \(\eta\) is therefore a lower bound for \(\mathcal S(\xi,\eta)\). Because the last two terms in \eqref{eq:minH} are affine in \(p\) at frozen \(\ell\), it suffices to bound the round metric expression \(\mathcal S_{\mathrm{rd}}(X,\eta)\) for general pairs \((X,\eta)\), including nonorthogonal ones.

Use the cotangent partial fraction expansion
\[
 X^t WX=|X|^2-2\sum_{j\ge1}\frac{|p\times X|^2}{(2\pi j)^2-|p|^2}.
\]
It and its first two \(p\)-derivatives converge uniformly on \(|p|\le\pi\), as the terms and derivative bounds are \(O(j^{-2})\). Normalize \(|\xi|=|\eta|=1\) and put \(q_j=(2\pi j)^2-|p|^2\). Twice differentiating and completing the square gives
\[
 \mathcal S_{\mathrm{rd}}(X,\eta)=4\sum_{j\ge1}\frac1{q_j}
 \left(\left|\eta\times X+\frac{2p\cdot\eta}{q_j}p\times X\right|^2
                    +\frac{|p\times X|^2}{q_j}\right).
\]
Keeping only \(j=1\), let \(U\) be the first norm and \(V=|p\times X|/\sqrt{q_1}\). Since \(\sqrt{q_1}+2|p|/\sqrt{q_1}\le2\pi+2/\sqrt3<8\),
\[
 |\eta\times X|+|p\times X|\le U+8V,\qquad
 \mathcal S_{\mathrm{rd}}(X,\eta)
 \ge\frac{(|\eta\times X|+|p\times X|)^2}{65\pi^2},
\]
using \(q_1\le4\pi^2\) and the Cauchy inequality \((U+8V)^2\le65(U^2+V^2)\).

On the plane perpendicular to \(p\), \(W\) has operator norm \(r/\sin r\) with \(r=|p|/2\). Thus \(\|W\|\le\pi/2<2\). The cotangent expansion also shows that \((1-r\cot r)/r\) increases on \([0,\pi/2]\) from zero to \(2/\pi<1\). The axis component of \(W-I\) vanishes, and its two perpendicular terms are a scalar and a quarter-turn, so
\[
 |(W-I)X|\le |p\times X|.
\]
For example, the squared norm on the perpendicular plane is \((1-f)^2+r^2\le 2r^2\le |p|^2\). Decompose \(X=\lambda\eta+B\) with \(B\perp\eta\). Orthogonality of \(\xi\) to \(\eta\) gives \(\lambda=-\ell\eta_1\). The stationarity equation entails
\[
 (\rho+\eta_1^2)\lambda=-\eta_1[B_1+((W-I)X)_1].
\]
Hence \(|\lambda|\le\rho^{-1}(|B|+|p\times X|)\). Also \(|\ell|\le2|X|/\rho\). We obtain
\[
 1=|\xi|\le(1+2/\rho)|X|
 \le(1+2/\rho)(1+1/\rho)(|\eta\times X|+|p\times X|).
\]
The prefactor equals \((2-a)/a^2\le2/a^2\). The lower bound \(a^4/(260\pi^2)\) follows; the round case uses \(\ell=0\). Homogeneity recovers arbitrary orthogonal pairs, and continuity yields the same bound in one-sided branch limits. Proposition~\ref{prop:disc} and continuity of \(G\) on its square show that every short-axis spectrum has a relative neighborhood of admissible sectional-curvature candidates. Since \(N>0\) for \(b=1,a>0\) (indeed \(N=a^2\)), these neighborhoods contain triaxial spectra. This proves Theorem \ref{thm:examples}(1).

\section{A rigorous negative rectangle}\label{sec:negative}
In the rectangle
\[
 |a-1/5|\le10^{-8},\qquad |b-99/100|\le10^{-8}
\]
the sectional numerator \(N\) increases in each parameter. In particular \(N\ge102499/25000000>0\). The metric has positive sectional curvature by \eqref{eq:curv}. Consider the fixed initial angular velocity \(u=(0,3,0)\) and the orthogonal pair \(\xi=e_3,\eta=e_1\). This principal-axis geodesic has lifted scalar \(\cos(3t/2)>0\) for \(0\le t\le1\), so by Theorem \ref{thm:geometry} its endpoint is in the smooth region.

To certify the sign on the rectangle, use the twelve-coefficient system and time recurrence to compute the direct quotient in \eqref{eq:hessian} along initial velocity \(u+\tau A^{-1}\eta\), including the three differential variables. Use \(m_0=32\) time steps, time degree \(q_0=24\), and dyadic denominator \(2^{176}\), scaling each formal perturbation by \(1/32\) and restoring its derivatives by the corresponding powers at output. Bound the whole-step scalar, and at the final step calculate \(M(\tau)\), its determinant and \(\xi^tA\operatorname{adj}(M)\xi\) via coefficients of degree at most two. Here the perturbation is \(A^{-1}\eta\) rather than \(w\), since the direct calculation divides by the determinant; the negative twice-second coefficient of the quotient is \(\mathcal S(\xi,\eta)\). Explicit interval coefficients are generated by the recurrence and \eqref{eq:tail}, with exact initial intervals as stated. The following decimal endpoints are rational and rounded outward:
\begin{table}[htbp]
\centering
\caption{Certified direct-quotient enclosures. Decimal endpoints are exact rationals.}\label{tab:rectangle}
\small
\[
\begin{array}{c|cc}
\hline
 & \text{whole rectangle}&(a,b)=(1/5,99/100)\\ \hline
 \min_{[0,1]}\operatorname{Re}q &\ge0.070720130&\ge0.070720130\\
 \det M & [0.138559686,0.138560309]&[0.138559997,0.138559998]\\
 H(\xi,p)&[-5.964199030,-5.964170125]&[-5.964184578,-5.964184577]\\
 \mathcal S&[-0.150668271,-0.140101673]&[-0.145384972,-0.145384971]\\\hline
\end{array}
\]
\end{table}
The positive lower determinant in Table~\ref{tab:rectangle} permits interval division. These bounds prove a strictly negative value throughout the rectangle. Independently, applying the no-division expression \eqref{eq:P} at its center, with chart quaternion \(r=(1,-1,-1,-1)\), directions \(4e_3,4e_1\), \(32\) steps, degree \(24\), \(128\) dyadic bits, gives
\[
 -\frac{322465276384627369724834232372491}
        {2^{116}}
 \le \Phi \le
 -\frac{322465276355459352634710304608857}
        {2^{116}}.
\]
Here \(\Phi=\max(P,-m)\); the negative interval independently proves the sign via the no-division test. This is consistent with the conversion prefactor \(256(ab)^2(\det M)^3\) for the rescaled directions. The estimates establish Theorem~\ref{thm:examples}(2). The accompanying exact rational-arithmetic checks reproduce the stated point and rectangle enclosures and the division-free sign certificate.

\section{A collapsing-inertia obstruction}\label{sec:collapse}
We finish with the limiting bound of Theorem \ref{thm:examples}(3). Write \(\beta\) for an accumulation value of \((1-b)/a^2\) along admissible spectra with \(a\downarrow0\). Sectional screening bounds it above, so it suffices to work along a convergent subsequence. Reparametrize the inverse inertia as
\[
 D=A^{-1}=\operatorname{diag}(a^{-1},1+\mu a^2,1),\quad
 \mu=\frac{1-b}{a^2b}\longrightarrow\beta.
\]
Take an oriented orthogonal frame \(e_1,Y,Z\) with original second axis \(\cos\theta\,Y-\sin\theta\,Z\), and initial momentum \(p=as e_1+tY+zZ\), where \(z\) now denotes the \(Z\)-component of momentum. Fix \(|s|<\pi,\ 0<t<\pi\), allowing \(z\) in a neighborhood of zero. We test the source direction \(Z\) and covector \(e_1\).

\subsection{Analytic extension of the local branch}
In the body momentum variables \(m_1=a\sigma\), the equations \(\dot m=m\times Dm\), together with the group equation, extend analytically to \(a=0\), because \(\dot\sigma=-\mu a m_2m_3\) and the other coefficients are bounded and analytic. At \(a=0\) we have constant \(\sigma=s\); the horizontal momentum rotates about \(e_1\) with angular speed \(-s\). The limiting endpoint map is therefore
\[
 E_0(s,t,z)=\exp(tY+zZ)\exp(se_1).
\]
The limiting trajectory has quaternion scalar \(\cos(\ell\sqrt{t^2+z^2}/2)\cos(\ell s/2)\) at time \(\ell\in[0,1]\), which is strictly positive, uniformly on a small neighborhood of the fixed \(s,t,z=0\). For all sufficiently small positive \(a\) on the admissible sequence, this trajectory is in the smooth minimizing region by Theorem \ref{thm:geometry}. The local analytic inverse at the limiting endpoint will be checked below. For the interpolation in \(\mu\) at fixed small \(a\), local analytic geodesic branches suffice.

For a branch write \(\Psi(E(p))=p^tDp/2\). Let \(R_i\) be the right-invariant vector field induced by the source Lie algebra basis and let \(X_i\) denote its pullback by the endpoint map to the \((s,t,z)\)-variables. First variation gives \(R_i\Psi=p_i\). In particular \(R_Z\Psi=z\), so put \(H=(R_Z^2\Psi)\circ E=X_Z z\), so the MTW value is \(-a^{-2}\partial_s^2H\).
At fixed endpoint, varying \(\mu\) in the energy of the geodesic gives the following identity, with \(K\) denoting the local energy-variation integral:
\[
 (\partial_\mu\Psi)\circ E=-a^2K,\qquad
 K=\tfrac12\int_0^1m_2(\ell)^2\,d\ell .
\]
The curve variation contributes zero because of fixed endpoints and the geodesic equation; the inertia variation is \(\partial_\mu A=-A(\partial_\mu D)A\), proving the formula. Differentiating \(R_i\Psi\) at fixed endpoint gives \(-a^2X_iK\) for the variation of the recovered momentum component. The chain rule for \(R_Z^2\Psi\) at fixed initial momentum thus gives
\begin{equation}\label{eq:mu}
 a^{-2}\partial_\mu H=-X_Z^2K+\sum_i(\partial_{p_i} H)X_iK .
\end{equation}
Here \(X_Z^2K=X_Z(X_ZK)\) is an iterated vector field, so differentiation acts on the coefficients of \(X_Z\) as well as on \(K\).

\subsection{Limiting inverse and differentiated formula}
Let \(y=tY+zZ,\ r=|y|,\ f=(r/2)\cot(r/2)\), and \(h=r\cot r\). Inverting the group-exponential derivative as above gives \(W=fI+(1-f)\widehat y\,\widehat y^t-[y]_\times/2\), with
\[
 W\xi=dy+W^te_1\,ds
\]
for the endpoint variation of \(E_0\). The first component has coefficient \(f>0\) in \(ds\); the other components then determine \(dy\). This establishes local invertibility. Solving these three linear equations for \(\xi=Z\) gives
\begin{equation}\label{eq:XZ}
 X_Z=-\frac{t}{2f}\partial_s+\frac{(1-h)tz}{r^2}\partial_t+
              \left(h+\frac{(1-h)z^2}{r^2}\right)\partial_z.
\end{equation}
For \(\xi=Y\) one gets \(X_Y=\partial_t\) at \(z=0\). These formulas follow using \(h=f-r^2/(4f)\), obtained from the cotangent double-angle identity. At the limit the function \(H=X_Zz\) is independent of \(s,\mu\). Hence \(a^{-1}\partial_s H\) extends analytically to \(a=0\), and the right-hand side of \eqref{eq:mu} does too, since \(\partial_{p_1}=a^{-1}\partial_s\). It follows that the coefficient of \(a\) in \(H\) is independent of \(\mu\).

At \(\mu=0\), the short-axis expression \eqref{eq:minH} from Section~\ref{sec:short} applies. With \(R=|p|\) and \(f(R)=(R/2)\cot(R/2)\), solving its momentum equation at \(z=0\) gives
\begin{equation}\label{eq:base}
 H=f(R)-\frac{(1-a)t^2}
   {4\{a+(1-a)[f(R)+(1-f(R))p_1^2/R^2]\}} .
\end{equation}
Indeed \(W_{ZZ}=f(R)\), \(e_1^tWZ=-t/2\), and \(W_{11}=f(R)+(1-f(R))p_1^2/R^2\) in these coordinates. This expression is analytic in \(a,s\) for fixed \(t\in(0,\pi)\) and even in \(p_1=as\). It gives \(a^{-1}\partial_s H\to0\) at \(z=0\), and the independence of the coefficient of \(a\) from \(\mu\) implies the same limit at every bounded \(\mu\). Expanding \(R=\sqrt{t^2+a^2s^2}\) to order \(a^2\) in \eqref{eq:base}, the limit of \(-a^{-2}\partial_s^2H\) at \(\mu=0\) is
\[
 S_0(t)=-f'(t)/t-T^2\left[f'(t)/t+2(1-f(t))/t^2\right],
 \qquad T=\tan(t/2).
\]
Indeed, the coefficient of \(a^2s^2\) in the first term of \eqref{eq:base} is \(f'(t)/(2t)\); inverting the denominator contributes \(t^2( f'(t)/(2t)+(1-f(t))/t^2)/(4f(t)^2)\) with positive sign. Multiplying their sum by \(-2\) gives the stated expression.

At \(a=0\), the other two momentum derivatives in \eqref{eq:mu} are \(\partial_tH=h'\) and \(\partial_z H=0\) at \(z=0\). Substituting \eqref{eq:XZ} and differentiating its coefficients at \(z=0\), using \(h'-h(1-h)/t=-t\), the limiting right-hand side of \eqref{eq:mu} is
\begin{equation}\label{eq:L}
 -T^2K_{ss}+2ThK_{sz}-h^2K_{zz}-tK_t,
 \qquad
 K=\frac{t^2+z^2}{4}+
 \frac14\operatorname{Re}\left(e^{2i\theta}(t+iz)^2
                   \int_0^1 e^{-2is\ell}\,d\ell\right).
\end{equation}
The expression for \(K\) follows by squaring the second-axis component of the horizontal rotating momentum and integrating half its square. In \eqref{eq:L}, the coefficient of \(K_t\) from \(-X_Z^2\) is \(-h(1-h)/t\), and that from the momentum correction is \(h'\), giving \(-t\); the coefficients of the other first derivatives vanish at \(z=0\). This computation uses derivatives before substituting \(z=0\).

\smallskip
\noindent\emph{Limit of the curvature.}
Analytic dependence on the compact \(\mu\)-interval permits passage to the limit in \eqref{eq:mu} with two \(s\)-derivatives. Integrate the identity in \(\mu\) from zero to the actual value, and use \eqref{eq:L}. Differentiation of the phase \(e^{-2is\ell}\) twice in the MTW derivative yields the limiting curvature
\[
 S_0(t)+\beta\,\operatorname{Re}\big(e^{2i\theta}J(t,s)\big),\qquad
 J(t,s)=\int_0^1
 \left(4T^2t^2\ell^4+8Tht\ell^3+2(h^2-t^2)\ell^2\right)
                  e^{-2is\ell}\,d\ell .
\]
All values of \(\theta\) are available, since the original second axis can be viewed in any oriented horizontal frame, with the test momentum and test vector chosen in that frame. Nonnegativity on the actual admissible sequence entails
\begin{equation}\label{eq:necessary}
 \beta |J(t,s)|\le S_0(t)\qquad (0<t<\pi,\ |s|<\pi).
\end{equation}

\subsection{Endpoint restriction}
Divide \eqref{eq:necessary} by \(T^2t^2\). First let \(t\uparrow\pi\), then \(s\uparrow\pi\). The right-hand side tends to \((\pi^2-8)/(4\pi^4)\), using \(f'(\pi)=-\pi/4,\ f(\pi)=0\). For the left-hand side, \(h/(Tt)\to-1/2\), and the limit of \(J/(T^2t^2)\) is
\begin{align*}
 \int_0^1(4\ell^4-4\ell^3+\ell^2/2)e^{-2\pi i\ell}\,d\ell
  &=-\frac6{\pi^4}+\frac5{4\pi^2}
       +i\left(\frac1{4\pi}-\frac3{\pi^3}\right).
\end{align*}
The last equality follows, for example, by the recurrence
\(I_m=-1/(2\pi i)+mI_{m-1}/(2\pi i)\) for
\(I_m=\int_0^1\ell^m e^{-2\pi i\ell}\,d\ell,\ m\ge1,\ I_0=0\).
Taking the modulus and rearranging proves
\[
 \beta\le\frac{\pi^2-8}{\sqrt{\pi^6+\pi^4-96\pi^2+576}}.
\]
The right-hand side is less than \(3/40\): using \(3.1415<\pi<3.1416\), one has
\[
 1600(3.1416^2-8)^2<
 9(3.1415^6+3.1415^4-96\cdot3.1416^2+576),
\]
an exact rational comparison. Since \(\beta\) was an arbitrary subsequential limit, the sequential limits from \(0<t<\pi,\ |s|<\pi\) prove Theorem~\ref{thm:examples}(3).

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}